\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath,microtype}
\DisableLigatures[i]{encoding=T1}
\usepackage{booktabs,enumitem,xcolor,fancyhdr,titlesec,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{HTML}{16344A}
\definecolor{teal}{HTML}{006960}
\definecolor{copper}{HTML}{A4471A}
\definecolor{muted}{HTML}{586C77}
\definecolor{ice}{HTML}{E2F1EF}
\definecolor{sand}{HTML}{FCE9D8}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Two wall thresholds for spherical Bruhat intervals and Lusztig's q-weight multiplicities},
  pdfauthor={Henry Shing, Xun Xie},
  pdfsubject={Affine Bruhat order and positive formulas for Lusztig's q-weight multiplicities},
  pdfkeywords={affine Bruhat order, Kostka-Foulkes polynomials, Kostant partitions, matchings},
  pdflang={en-US},
  bookmarksnumbered=true]{hyperref}

\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
\fi

\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{ink}\thepage}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{teal}}{\thesubsection.}{.52em}{}
\titlespacing*{\section}{0pt}{1.25em plus .25em minus .1em}{.45em}
\titlespacing*{\subsection}{0pt}{.92em plus .2em minus .1em}{.28em}
\setlist{leftmargin=1.6em,topsep=.25em,itemsep=.15em,parsep=0pt}
\renewcommand{\arraystretch}{1.13}
\allowdisplaybreaks[1]
\newtheoremstyle{statement}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\one}{\mathbf 1}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\htc}{\operatorname{ht}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\A}{\mathcal A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\I}{\mathcal I}
\newcommand{\len}{\ell}
\newcommand{\inv}{\operatorname{Inv}}
\newcommand{\cov}{\lessdot}
\newcommand{\Cut}{{\mathcal C}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\g}{\mathfrak g}
\newcommand{\bb}{\mathfrak b}
\newcommand{\nn}{\mathfrak n}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Klm}{K^{\Phi^\vee}_{\lambda\mu}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\coef}[1]{[q^{#1}]}
\title{Two wall thresholds for spherical Bruhat\\[3pt]
  intervals and Lusztig's \(\boldsymbol{q}\)-weight multiplicities}
\author{Henry Shing and Xun Xie}
\newcommand{\affiliation}{Beijing Institute of Technology}
\date{December 18, 2026}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{first}%
  {\centering
    {\fontsize{19}{22}\selectfont\bfseries\color{ink}\@title\par}
    \vspace{10pt}
    {\large\@author\par}
    \vspace{2pt}
    {\itshape\affiliation\par}
    \vspace{3pt}
    {\small\@date\par}}%
  \vspace{8pt}}
\makeatother
\renewenvironment{abstract}
  {\begin{list}{}{\setlength{\leftmargin}{1.4em}\setlength{\rightmargin}{1.4em}%
      \setlength{\topsep}{3pt}\setlength{\parsep}{3pt}}%
   \item\small\textbf{\color{teal}Abstract.}\enspace}
  {\end{list}}

\begin{document}
\maketitle
\begin{abstract}
Let $\mu\leq\lambda$ be dominant integral coweights of a finite
crystallographic root system. We prove that the isometry class of
Libedinsky's polytope determines the spherical affine Bruhat interval
of this pair, resolving his Conjecture 1. From the same data we construct
a degree-preserving matching in Lusztig's alternating formula for the
dual root system. It pairs signed Kostant partitions along strong Bruhat
covers and leaves only partitions over the identity, giving a positive
formula for the $q$-weight multiplicity. The two constructions have
different thresholds. Write $\lambda-\mu=\sum_i m_i\alpha_i^\vee$
and $b_i=\langle\lambda,\alpha_i\rangle+1$. Translating both endpoints
by the $i$th fundamental coweight changes the interval exactly when
$b_i<2m_i$ and the polynomial exactly when $b_i\leq m_i$. Under simultaneous dominant
translation, all rank sizes and all polynomial coefficients weakly
increase. We determine the first change in each sequence, read from
the top, and the exact times at which the two sequences stabilize.
\end{abstract}

\section{Two questions about the same polytope}\label{intro}

In an example of Libedinsky \cite[pp.~2--3]{L}, two weight spaces in
types $D_5$ and $E_6$ have dimension $98$. Their graded multiplicities
agree in every degree. Libedinsky explains this coincidence by associating
a Euclidean polytope to each pair of weights and proving that its
isometry class determines Lusztig's $q$-analogue of weight multiplicity
\cite[Theorem~1]{L}. In this example we will identify two Bruhat
intervals with $295\,642$ elements each and exhibit a single cancellation
rule leaving $98$ partitions in both types (Section~\ref{sec:examples}).

Two questions in \cite[\S\S6.1--6.2]{L} motivate the constructions.
Does the polytope determine the whole spherical Bruhat interval?
Can its geometry be used to pair terms of opposite sign in Lusztig's
formula? We answer both questions by recording how far the shifted
chamber walls cut into a box. Moving one wall can change the interval
while preserving the polynomial. Figure~\ref{fig:a2} shows the
distinction already in type $A_2$.

\subsection{Conventions and wall data}
Let $\Phi$ be a finite reduced crystallographic root system, with simple
roots $(\alpha_i)_{i\in S}$, positive roots $\Phi^+$, Weyl group $W$,
longest element $w_0$ and coroot lattice $Q^\vee$. Write
$\eta_i=\pair{\eta}{\alpha_i}$ for the Dynkin labels of a coweight
and $\omega_i^\vee$ for the fundamental coweights.
Take dominant integral coweights $\mu,\lambda$ with
\begin{equation}\label{difference}
 \zeta=\lambda-\mu=\sum_{i\in S}m_i\alpha_i^\vee,\qquad
 m_i\in\Z_{\ge0},\qquad H=\sum_i m_i,\qquad I=\{i:m_i>0\}.
\end{equation}
Order $\mu+Q^\vee$ by the nonnegative simple coroot cone. For $T\subseteq S$ write
$W_T,\Phi_T$ for the standard
parabolic subgroup and its root system. On the multiplicity side the
simple roots are $\eps_i=\alpha_i^\vee$ of the dual system. Both constructions use the matrix
\[
 C_{ij}=\pair{\alpha_j^\vee}{\alpha_i}
       =\pair{\eps_j}{\eps_i^\vee},\qquad \lambda_i-\mu_i=(Cm)_i.
\]
We normalize the long coroots in each component to have squared length two.

The box and its intersection with the shifted dominant chamber are
\[
 \Pi=\mu+\sum_{i\in S}[0,m_i]\alpha_i^\vee,\qquad
 P=P^{\Phi^\vee}_{\mu,\lambda}=\{z\in\Pi:z_i\ge-1\text{ for all }i\}.
\]
The off-diagonal signs of $C$ give $\min_{z\in\Pi}z_i=\lambda_i-2m_i$.
Set
\begin{equation}\label{walls}
 b_i=\lambda_i+1,\qquad \delta_i=2m_i-b_i,\qquad
 \Cut=\{i:b_i<2m_i\},\qquad J=\{i:b_i\le m_i\}.
\end{equation}
The \emph{cutting walls} $\Cut$ and the \emph{active walls} $J$ satisfy
$J\subseteq\Cut\subseteq I$. The wall $z_i=-1$ meets the line
$\lambda-t\alpha_i^\vee$ at $t=b_i/2$. It removes a positive length of
the edge exactly for $i\in\Cut$, and reaches or passes the midpoint
exactly for $i\in J$. A wall with $\delta_i=0$ just touches the box.
For later use, integrality and dominance give
\begin{equation}\label{noncut}
 \lambda_i\ge 2m_i-1\quad\text{and}\quad\lambda_i\ge m_i
 \qquad(i\notin\Cut).
\end{equation}

\subsection{The three results}
Use the antidominant base alcove
\[
 A^-=\{z:-1<\pair{z}{\beta}<0\text{ for all }\beta\in\Phi^+\},
 \qquad A^+=w_0A^-.
\]
Identify alcoves with $W_{\aff}=Q^\vee\rtimes W$ by its action on $A^-$.
Let $\theta(\eta)$ correspond to the alcove $\eta+A^+$, even when the
integral coweight $\eta$ is outside $Q^\vee$. The two objects of interest are
\[
 \I(\mu,\lambda)=[\theta(\mu),\theta(\lambda)],
 \qquad K(q)=\Klm(q).
\]
By the Lusztig--Kato theorem \cite{Kato,Lu}, the latter is the
Kazhdan--Lusztig polynomial of these endpoints up to normalization
\cite[\S6.1]{L}. The two constructions below are independent of any
general combinatorial invariance assertion for Kazhdan--Lusztig polynomials.

\begin{mainthm}[Interval reconstruction]\label{main}
Up to relabelling, the data
\begin{equation}\label{data}
 \mathcal D_{\Cut}=\bigl(C_{I,I},\,m|_I,\,\Cut,\,(b_i)_{i\in\Cut}\bigr)
\end{equation}
determine the entire poset $\I(\mu,\lambda)$. An identification of these
data gives an explicit isomorphism, also across ambient root systems.
Consequently, isometric polytopes $P$ give isomorphic intervals.
\end{mainthm}

The last assertion is Conjecture~1 of \cite[\S6.1]{L}. Indeed, when the
support is nonempty, the metric reconstruction theorem
\cite[Theorem~3 and Remark~2]{L} matches the Gram matrices of the supported simple
coroots, the widths $m_i$ and the positive depths $\delta_i$.
For the Gram matrix $G$ one has $C_{ij}=2G_{ij}/G_{ii}$, and
$b_i=2m_i-\delta_i$ on $\Cut$. An empty support gives a point, a
singleton interval and $K(q)=1$. Sections~\ref{sec:lift}
and~\ref{sec:transport} prove the first assertion of Theorem~\ref{main}.

For the second result let $\Psi=(\Phi_I)^\vee$ and let $\cP_k(v)$
be the set of multisets of $k$ positive roots of $\Psi$ with sum $v$.
In particular, $\cP_0(0)$ consists of the empty partition. An
occurrence in a partition may be lowered by replacing it with
$\gamma-\eps_i\in\Psi^+$ for $i\in J$. We make the graph precise in
Section~\ref{sec:matching}.

\begin{mainthm}[Positive matching]\label{thm:main}
With $\mathcal D_J=(C_{I,I},\,m|_I,\,J,\,(b_i)_{i\in J})$ one can
match the signed partitions of Lusztig's formula in each degree along
strong Bruhat covers, using only the indicated lowerings. The matching
covers every partition over a nonidentity Weyl group element. For any
choice of total orders on $\cP_k(\zeta)$, the test in
\eqref{eq:certificate} specifies sets $\cS_k\subseteq\cP_k(\zeta)$ with
\begin{equation}\label{eq:positive}
 K(q)=\sum_{k=0}^{H}\ \sum_{P_0\in\cS_k}q^k .
\end{equation}
\end{mainthm}

This answers the matching question in \cite[\S6.2]{L}. The test uses
the full graph in a fixed degree. We give more direct rules when the
widths on $J$ are one (Section~\ref{sec:unit}) or when the nodes of $J$
are pairwise orthogonal (Section~\ref{sec:orth}).

To compare translations, put
\[
 f_r=\#\{X\in\I(\mu,\lambda):\ell(\theta(\lambda))-\ell(X)=r\},
 \qquad g_r=\coef{H-r}K(q).
\]
We read both sequences from the top. The interval has length $2H$,
and $K$ is monic of degree $H$, as proved below.

\begin{mainthm}[First changes and stabilization]\label{first}
Translate both endpoints by a dominant integral coweight $\tau$. For
$(a,T)=(f,\Cut)$ or $(g,J)$ set $T_\tau=\{i\in T:\tau_i>0\}$.
Let $\Delta a_r$ be the translated value minus the original value.
Then $\Delta a_r\ge0$ for every $r$. If $T_\tau$ is empty, the
corresponding interval up to isomorphism or polynomial is unchanged.
Otherwise, for $d_T=\min_{i\in T_\tau}b_i$,
\begin{equation}\label{firstchange}
 \Delta a_r=0\quad(0\le r<d_T),\qquad
 \Delta a_{d_T}=\#\{i\in T_\tau:b_i=d_T\}.
\end{equation}
Along $(\mu+n\tau,\lambda+n\tau)$ the least integers $n\ge0$ from
which the two objects remain constant are
\begin{equation}\label{stabilization}
 n_{\I}=\max_{i\in\Cut_\tau}
       \left\lceil\frac{2m_i-b_i}{\tau_i}\right\rceil,\qquad
 n_K=\max_{i\in J_\tau}
       \left\lceil\frac{m_i+1-b_i}{\tau_i}\right\rceil ,
\end{equation}
where the empty maximum is zero. In particular $n_K\le n_{\I}$.
\end{mainthm}

In Section~\ref{sharp} we prove \eqref{firstchange} by tracing the
splitting of alcove labels and the disappearance of a simple-reflection
term. For a wall with $m_i<b_i<2m_i$, translation in its fundamental
coweight direction changes the interval and preserves the polynomial.
Here we compare translates in a fixed root system.

\subsection{One edge in type \texorpdfstring{$A_2$}{A2}}\label{sec:a2}
In fundamental coweight coordinates take
\[
 m=(2,3),\qquad \mu_n=(n,1),\qquad\lambda_n=(n+1,5),\qquad n\ge0.
\]
Here $H=5$, $b=(n+2,6)$ and $\delta=(2-n,0)$. Write
$z=\mu_n+x\alpha_1^\vee+y\alpha_2^\vee$. Inside the rectangle of
coefficients $0\le x\le2$, $0\le y\le3$, the only inequality that can
remove a corner is $2x-y\ge-1-n$.

\newcommand{\wallpanel}[4]{%
\begin{minipage}[t]{.324\linewidth}
\centering
{\small\bfseries\color{ink}$n=#1$ \enspace #2}\par\vspace{3pt}
\begin{tikzpicture}[x={(1.04cm,0cm)},y={(-.52cm,.9006664cm)},
   line join=round,line cap=round,font=\scriptsize]
 \path[use as bounding box] (-1.85cm,-.54cm) rectangle (2.38cm,3.26cm);
 \fill[sand] (0,0)--(2,0)--(2,3)--(0,3)--cycle;
 \fill[ice] (0,0)--(2,0)--(2,3)--(#3,3)--(0,{1+#1})--cycle;
 \draw[muted,densely dashed,line width=.48pt] (0,0)--(0,3)--(2,3);
 \draw[ink,line width=.85pt] (0,{1+#1})--(0,0)--(2,0)--(2,3)--(#3,3);
 \foreach \a in {0,1,2} \foreach \b in {0,1,2,3}{
   \pgfmathtruncatemacro{\keep}{2*\a-\b+1+#1}
   \ifnum\keep<0 \fill[muted!58] (\a,\b) circle (1.03pt);
   \else \fill[ink] (\a,\b) circle (1.08pt);\fi}
 \draw[copper!90,line width=.56pt] (-.20,{.6+#1})--({#3+.2},3.4);
 \draw[copper,line width=1.55pt] (0,{1+#1})--(#3,3);
 \fill[copper] (#3,3) circle (1.7pt);
 \fill[white] (1,3) circle (2.45pt);
 \draw[teal,line width=.85pt] (1,3) circle (2.27pt);
 \node[above right=-1pt,ink] at (2,3) {$\lambda_{#1}$};
 \node[below=1pt,ink] at (0,0) {$\mu_{#1}$};
\end{tikzpicture}\par
{\small $|\I|=#4$}
\end{minipage}}
\begin{figure}[htbp]
\centering
\wallpanel{0}{Midpoint}{1}{132}\hfill
\wallpanel{1}{Shallow cut}{.5}{156}\hfill
\wallpanel{2}{Contact}{0}{164}
\caption{Three translates in $A_2$, aligned at their lower corners.
The open circle marks the midpoint of the edge from $\lambda_n$ in
direction $-\alpha_1^\vee$. The vertical line is the first shifted wall.
The dots mark the coroot grid. Interval sizes appear below the diagrams.}
\label{fig:a2}
\end{figure}

The identity partitions of $2\eps_1+3\eps_2$ use zero, one or two
copies of $\eps_1+\eps_2$, giving $q^5+q^4+q^3$. At $n=0$ exactly
one pair cancels,
\[
 \bigl(1,\{\eps_1+\eps_2,\eps_1+\eps_2,\eps_2\}\bigr)
 \longleftrightarrow
 \bigl(s_1,\{\eps_2,\eps_2,\eps_2\}\bigr).
\]
At $n=1$ this pair loses its odd vertex. The change in $g_2$ is one.
The interval still changes at the next step, now first at corank three.
Direct enumeration gives
\begin{equation}\label{a2counts}
\begin{array}{c@{\qquad}rrrr@{\qquad}l}
\toprule
 n& f_0& f_1& f_2& f_3& K(q)\\
\midrule
 0&1&4&9 &14&q^4+q^5\\
 1&1&4&10&17&q^3+q^4+q^5\\
 \ge2&1&4&10&18&q^3+q^4+q^5\\
\bottomrule
\end{array}
\end{equation}
Thus $n_K=1$ and $n_{\I}=2$ for $\tau=\omega_1^\vee$. In
Section~\ref{sec:examples} the same constructions will compare pairs in
different root systems.

\section{Lifting saturated chains of alcoves}\label{sec:lift}

The main obstacle to transporting an interval is that an alcove can
have several useful labels. We first lift whole chains so that both
finite factors of a label satisfy a common support bound. In
Section~\ref{sec:transport} we use the bound to control the ambiguity.

We recall the standard Coxeter facts used below \cite{BB,H}. Write
$\ell$ for length in either Coxeter group and $\cov$ for a Bruhat cover.
Alcove length
is the number of hyperplanes separating the alcove from $A^-$. Reflection
in a hyperplane increases Bruhat order precisely when the alcove and $A^-$
are on the same side. Covers are exactly reflections with length increase one.
Bruhat order is graded by length. For $w\in W$, let $\supp(w)$ be the set
of indices occurring in a reduced word, and put
$\inv(w)=\{\beta\in\Phi^+:w\beta<0\}$. Here $<0$ for a root means negative.
Then
\begin{equation}\label{support}
 \supp(w)=\bigcup_{\beta\in\inv(w)}\supp(\beta).
\end{equation}
Indeed an element generated away from $i$ preserves the $\alpha_i$-coefficient
of every root. Conversely, in a reduced word containing $s_i$, the inverse of
the suffix following its last occurrence sends $\alpha_i$ to an inversion
of $w$ with $\alpha_i$-coefficient one, since the preceding prefix sends
$\alpha_i$ to a positive root.
The support of $\beta^\vee$ in the simple coroot basis equals that of $\beta$
in the simple root basis.

\lead{Endpoint comparison}Starting at $\xi=\lambda$, if
$\xi-\mu=\sum_i d_i\alpha_i^\vee\ne0$ with $d_i\ge0$, some $d_i>0$ has
$\xi_i>0$. Indeed $(\xi,\xi-\mu)=\|\xi-\mu\|^2+(\mu,\xi-\mu)>0$ in the
invariant Euclidean metric. Since $\xi_i\ge1$, the two successive reflections
in $z_i=\xi_i$ and $z_i=\xi_i-1$ give strict Bruhat decreases
\[
 \xi+A^+\ >\ \xi+s_i A^+\ >\ (\xi-\alpha_i^\vee)+A^+ .
\]
Each hyperplane separates the current alcove from $A^-$. Iteration reaches
$\mu+A^+$, even if the intermediate $\xi$ are not dominant.

\subsection{Alcove labels and their length}
Use triples $T=(\nu,u,v)$ with $\nu\in\mu+Q^\vee$ and $u,v\in W$. Put
\begin{align}
 \A(T)&=u(\nu+v^{-1}A^+),\label{alcove}\\
 F_T(\beta)&=\pair{\nu}{\beta}+1-\one_{u\beta<0}-\one_{v\beta<0}
 \qquad(\beta\in\Phi).\label{F}
\end{align}
The function $F_T$ is odd. Call $T$ \emph{admissible} when
$F_T(\beta)\ge0$ for every $\beta\in\Phi^+$.
A coweight translation preserves the arrangement. In \eqref{alcove}
we use the resulting alcove, so no coweight is assumed to be a coroot.

Two labels $T,\widetilde T$ give the same alcove exactly when there is
$r\in W$ such that
\begin{equation}\label{same}
 \widetilde u=ur,\qquad \widetilde v=vr,\qquad
 \widetilde\nu=r^{-1}\nu .
\end{equation}
In fact, the two affine maps $u t_\nu v^{-1}$ and
$\widetilde u t_{\widetilde\nu}\widetilde v^{-1}$ taking $A^+$ to that
alcove differ on the left by an element of $W_{\aff}$, since $W$ acts
trivially on the coweight lattice modulo $Q^\vee$. Simple transitivity
forces equality of the maps. Comparing their linear and translation parts
gives \eqref{same}. In that case $F_{\widetilde T}(\beta)=F_T(r\beta)$.
In particular, for $\eta=\mu,\lambda$, the label $(\eta,1,1)$ has strictly
positive $F$ on $\Phi^+$ and is the unique admissible label of $\eta+A^+$.

Put $2\rho=\sum_{\beta>0}\beta$ and $N=|\Phi^+|$. For $\beta>0$, the
floors of the $u\beta$-coordinate on $\A(T)$ and $A^-$ are respectively
$\pair{\nu}{\beta}-\one_{v\beta<0}$ and $-1+\one_{u\beta<0}$. Counting the
separating hyperplanes in these directions gives
\begin{equation}\label{length}
 \len(\A(T))=\sum_{\beta>0}|F_T(\beta)|
 \ \ge\ N+\pair{\nu}{2\rho}-\len(u)-\len(v),
\end{equation}
with equality exactly for admissible labels. Applied at the two
endpoints, this proves that the interval has length
$\pair{\lambda-\mu}{2\rho}=2H$.

\subsection{The two possible steps}
The next lemma expresses the covering rule of Schremmer
\cite[Proposition 4.5]{S} in these coordinates. We give a direct proof to
keep track of the base alcove and all equality cases.

\begin{lemma}\label{lift}
Given any admissible label of $X$ and any cover $X\cov Y$, one can label
$Y$ admissibly by the following changes to the coweight and to just one of
the finite factors, denoted by $w$,
\begin{equation}\label{move}
 w\longmapsto ws_\beta,\qquad \nu\longmapsto\nu+t\beta^\vee,\qquad
 \len(ws_\beta)-\len(w)=2t\,\htc(\beta^\vee)-1
\end{equation}
where $\beta\in\Phi^+$ and $t\in\{0,1\}$.
Conversely, a step \eqref{move}
between admissible labels projects to an upward cover.
\end{lemma}
\begin{proof}
Write $h=\htc(\beta^\vee)=\pair{\beta^\vee}{2\rho}/2$.
We use $\len(s_\beta)\le 2h-1$. Indeed
$\rho-s_\beta\rho=\sum_{\gamma\in\inv(s_\beta)}\gamma$.
Pairing with $\beta^\vee$ gives $2h$ on the left. Each summand contributes
a positive integer since $s_\beta\gamma<0$, and $\gamma=\beta$ contributes two.

The reflecting hyperplane of the cover can be written
$\pair{z}{u\beta}=k$ with $\beta>0$, $k\in\Z$. Set $d=\pair{\nu}{\beta}$.
Reflecting the alcove gives the identities
\begin{equation}\label{reflection}
 Y=\A(\nu-k\beta^\vee,us_\beta,v)
  =\A(\nu+(k-d)\beta^\vee,u,vs_\beta).
\end{equation}
The alcoves $X,A^-$ are on the same side of this hyperplane.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item If both are above it, use the first label with $w=u$ and $t=-k$.
The $u\beta$-coordinate on $A^-$ shows $t\ge0$, and $t=0$ implies $u\beta<0$.
\item If both are below it, use the second label with $w=v$ and $t=k-d$.
The $u\beta$-coordinate on $X$ equals $d$ plus the $v\beta$-coordinate
on $A^+$. Thus $t\ge0$, and $t=0$ implies $v\beta<0$.
\end{itemize}
By \eqref{length} for the chosen label and equality for $X$,
\[
 1=\len(Y)-\len(X)\ \ge\ 2th-\bigl(\len(ws_\beta)-\len(w)\bigr).
\]
If $t=0$, then $w\beta<0$ and the right side is at least one.
If $t\ge1$, it is at least $2(t-1)h+1$ by the reflection length bound.
In both cases equality follows, $t\le1$, and the chosen label is admissible.
Conversely, \eqref{reflection} with $k=-t$ or $k=d+t$ gives a reflection,
and \eqref{length} gives length increase one.
\end{proof}

\begin{lemma}\label{budget}
Every saturated chain from $\theta(\mu)$ to $\theta(\lambda)$ lifts to
admissible labels connected by \eqref{move}. At every step, writing
$\nu=\mu+\sum_i a_i\alpha_i^\vee$, one has
\begin{equation}\label{budgeteq}
 \one_{i\in\supp(u)}+\one_{i\in\supp(v)}\ \le\ a_i\ \le\ m_i
 \qquad(i\in S).
\end{equation}
In particular $u,v\in W_I$, and every step uses $\beta\in\Phi_I^+$.
\end{lemma}
\begin{proof}
Start with $(\mu,1,1)$ and apply Lemma~\ref{lift} successively. The last
label has to be $(\lambda,1,1)$ by uniqueness. The $a_i$ are nondecreasing,
giving the upper bounds. At $t=0$ the changed finite factor goes down in
Bruhat order, so its support cannot grow by the subword property. At $t=1$
any new index belongs to $\supp(\beta)$, as $s_\beta$ belongs to the
parabolic generated by this support. Its coordinate increases by at least
one, and only one factor changes. This proves the lower bounds by induction.
Finally $s_\beta=w^{-1}(ws_\beta)\in W_I$ implies $\beta\in\Phi_I$,
also by \eqref{support} applied to the inversion $\beta$ of $s_\beta$.
\end{proof}

\section{Cutting walls and transport of the interval}\label{sec:transport}
\subsection{A strict inequality outside the cutting subsystem}

A wall may meet $\Pi$ without cutting it. At such a wall the inequality
$F_T(\beta)\ge0$ need not be strict. The lower bound in \eqref{budgeteq}
will isolate the possible equalities.

\begin{lemma}\label{strict}
Suppose $T=(\nu,u,v)$ satisfies \eqref{budgeteq} and $F_T\ge0$ on
$\Phi_\Cut^+$. Then it is admissible. Moreover, for $\beta\in\Phi^+$
and $i\in\supp(\beta)\setminus\Cut$,
\begin{equation}\label{strictineq}
 a_i>0\quad\Longrightarrow\quad F_T(\beta)>0 .
\end{equation}
\end{lemma}
\begin{proof}
Write $\nu=\lambda-\sum_i d_i\alpha_i^\vee$ with $d_i=m_i-a_i\ge0$.
We first move $\nu$ by $W_\Cut$ to a coweight $\xi$ dominant on $\Cut$,
keeping $\xi\le\lambda$. Initially all pairings with $\Phi_\Cut^+$ are
at least $-1$ by \eqref{F}. If a simple pairing in $\Cut$ is negative,
it equals $-1$. Reflecting adds one simple coroot and preserves the
lower bound on all positive subsystem roots, since the other positive
roots are permuted. The coefficient of that coroot in the current
difference from $\lambda$ is positive, for otherwise the simple pairing
would be at least $\lambda_i\ge0$. Hence the difference stays nonnegative
and its height drops at each step. We obtain
\[
 \xi=\lambda-\sum_i d_i^*\alpha_i^\vee,\qquad
 d_i^*\ge0,\qquad d_i^*=m_i-a_i\quad(i\notin\Cut).
\]

Fix $\beta=\sum c_i\alpha_i\in\Phi^+\setminus\Phi_\Cut^+$.
Every root in $W_\Cut\beta$ is positive and has the same coefficients
$c_i$ outside $\Cut$. Choose $\gamma$ in this orbit antidominant on $\Cut$,
so $\pair{\alpha_j^\vee}{\gamma}\le0$ for $j\in\Cut$. Then
\begin{equation}\label{minimum}
 \pair{\nu}{\beta}\ge\pair{\xi}{\gamma}.
\end{equation}
Indeed, write $\xi=p\nu$, $p\in W_\Cut$. Starting with $p\beta$, reflecting
in simple roots in $\Cut$ with positive coroot pairing only decreases
the root height and weakly decreases the pairing with $\xi$. This gives
the required $\gamma$.

If $\gamma$ is not simple, $s_i\gamma$ is positive for every $i$, so
$\pair{\alpha_i^\vee}{\gamma}\le c_i$ for $i\notin\Cut$. Consequently
\begin{equation}\label{rootbound}
 \pair{\xi}{\gamma}
 \ \ge\ \sum_{i\notin\Cut}c_i(\lambda_i-d_i^*)
 \ \ge\ \sum_{i\notin\Cut}c_i a_i .
\end{equation}
Here dominance of $\lambda$ allows us to discard its contributions in
$\Cut$, and \eqref{noncut} gives the second inequality.
If $\gamma$ is simple, it is $\alpha_j$ with $j\notin\Cut$, and
\begin{equation}\label{simplebound}
 \pair{\xi}{\gamma}\ge\lambda_j-2d_j^*\ge 2a_j-1 .
\end{equation}
Thus $\pair{\nu}{\beta}\ge-1$ in every case, and it is at least $a_i$
whenever $i\in\supp(\beta)\setminus\Cut$ and $a_i>0$.

For each such outside index $i$, \eqref{support} and \eqref{budgeteq} give
$\one_{u\beta<0}+\one_{v\beta<0}\le a_i$. If $a_i>0$ this yields
$F_T(\beta)\ge1$. If all outside indices of $\beta$ have $a_i=0$, both
indicators vanish and $F_T(\beta)\ge0$ as well.
\end{proof}

\begin{lemma}\label{rigid}
If two admissible labels satisfying \eqref{budgeteq} give the same alcove,
the element $r$ of \eqref{same} lies in $W_\Cut$.
\end{lemma}
\begin{proof}
For $\beta>0$ with $r^{-1}\beta<0$, admissibility and oddness give
$0\le F_T(\beta)=F_{\widetilde T}(r^{-1}\beta)\le0$.
By Lemma~\ref{strict} and \eqref{support}, every $i\in\supp(r)\setminus\Cut$
therefore has $a_i=0$. Interchanging the two labels gives $\widetilde a_i=0$
as well, since $\supp(r^{-1})=\supp(r)$. Now \eqref{budgeteq} excludes $i$
from the supports of both $u$ and $\widetilde u$, contradicting
$r=u^{-1}\widetilde u$. Thus no such $i$ exists.
\end{proof}

\subsection{The isomorphism}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose two given pairs have the same data \eqref{data}.
Identify the supported nodes. Their parabolic Weyl groups $W_I$
are identified by the simple generators, preserving length, roots, coroots
and their coordinates. For an alcove in the interval choose a saturated
chain through it and a lift as in Lemma~\ref{budget}. Transport its label by
\begin{equation}\label{transport}
 (\nu,u,v)\longmapsto
 (\nu',u',v'),\qquad
 \nu'=\mu'+\sum_{i\in I} a_i(\alpha_i')^\vee ,
\end{equation}
where prime denotes the identification on supported objects. Take the
alcove $\A'(\nu',u',v')$ in the second system.

To see that this transports chains, first note that \eqref{budgeteq} is
preserved, with zero coordinates outside the respective supports. For
$j\in\Cut$ we know
\begin{equation}\label{known}
 \nu_j=\lambda_j-\sum_{i\in I}(m_i-a_i)\pair{\alpha_i^\vee}{\alpha_j}
       =\nu'_j .
\end{equation}
Hence $F$ agrees on $\Phi_\Cut^+$, including the signs of $u\beta,v\beta$
computed in $\Phi_I$. Lemma~\ref{strict} gives admissibility everywhere.
The finite steps \eqref{move} are unchanged, so Lemma~\ref{lift} gives a
saturated chain between the required endpoints.

To see independence of the chain and lift, two labels of the same alcove
are related by \eqref{same} with $r\in W_\Cut$ by Lemma~\ref{rigid}.
The coefficients of $r^{-1}\nu-\nu$ are determined by \eqref{known} and
the Cartan entries on $\Cut$. Indeed, apply a word for $r^{-1}$ one letter
at a time, using $s_j\eta-\eta=-\eta_j\alpha_j^\vee$ and updating the
pairings on $\Cut$. Thus $\widetilde\nu'=(r')^{-1}\nu'$, and the two
transported labels give the same alcove by \eqref{same}.

Transport in the other direction gives the inverse, since a transported
chain and its labels can be used on the way back. Every cover in the interval
lies on a saturated chain from $\theta(\mu)$ to $\theta(\lambda)$.
The two inverse maps therefore preserve all covers and hence the order.
\end{proof}

\subsection{Reconstructing the Hasse diagram}
One can work entirely with \eqref{data}. Use vertices $(a,u,v)$ satisfying
\eqref{budgeteq} and the tests $F_T\ge0$ on $\Phi_\Cut^+$ from \eqref{known}.
Draw arrows \eqref{move} in $\Phi_I$. Keep only vertices and arrows on
directed paths from $(0,1,1)$ to $(m,1,1)$. Identify vertices by
\eqref{same} with $r\in W_\Cut$, computed using \eqref{known}, and discard
duplicate arrows. Lemmas~\ref{lift}, \ref{budget}, \ref{strict} and~\ref{rigid} show that this is precisely
the Hasse diagram. The rank of a vertex is
$2\sum_i a_i-\len(u)-\len(v)$ by \eqref{length}.

\lead{A boundary example}
In type $A_2$, take $\mu=(0,1)$ in fundamental coweight coordinates and
$m=(1,1)$, so $\lambda=(1,2)$ and $\delta=(0,-1)$. At $a=(0,1)$, $u=v=1$,
one has $\nu_1=-1$ and $F_T(\alpha_1)=0$. The change $r=s_1$ in
\eqref{same} produces another admissible label with $\widetilde a=(1,1)$
and $\widetilde u=\widetilde v=s_1$. It violates \eqref{budgeteq} at
$i=1$. Thus arbitrary admissible labels need not satisfy the conclusion
of Lemma~\ref{rigid}. Lifting from the lower endpoint is essential.

\lead{Extending a partial chain}
Every reachable label satisfying the tests already has a continuation
to the top. In fact, every admissible label with $\nu\le\lambda$ satisfies
$\A(T)\le\theta(\lambda)$. To see this, remove left descents of $u,v$
one at a time. Each removal deletes one inversion and preserves the
others, so $F$ stays nonnegative. This is a step \eqref{move} with $t=0$
since a left simple reflection is a right reflection in a conjugate root.
We reach $\nu+A^+$. All pairings of $\nu$ with positive roots are at least
$-1$. As in Lemma~\ref{strict}, reflect negative simple pairings until
reaching a dominant coweight below $\lambda$. Each step at $\nu_i=-1$
increases Bruhat order, by reflecting $\nu+A^+$ first at $z_i=0$, then
at $z_i=1$, to give $(\nu+\alpha_i^\vee)+A^+$. The endpoint comparison
in Section~\ref{sec:lift} finishes the argument. A saturated continuation therefore
exists, and Lemma~\ref{lift} lifts it from the prescribed label.

\section{A positive rule for root partitions}\label{sec:matching}

Charge assigns degrees to tableaux in type $A$ \cite{LS} and to
crystal elements in type $C_2$ \cite{PT}. Here the degree of a
Kostant partition is its number of parts. A related
approach in type $A$ is due to Lecouvey, Lenart and Schultze
\cite[\S\S5--6]{LLS}. They use modified crystal operators to propose
a sign-reversing involution, with their Theorem~6.6 conditional on
Conjectures~5.5 and~6.4 of that version. We allow all strong Bruhat covers.
The key step is to show that the graph contains the nonzero entries
of a differential whose complex is exact in positive degrees.

\subsection{From cutting walls to active walls}
For weights of $\Phi^\vee$ write $\widehat\lambda=\lambda+\rho^\vee$,
where $\rho^\vee$ is half the sum of the positive coroots of $\Phi$.
Define $\widehat\mu$ in the same way. The summand indexed by $w\in W$
in Lusztig's formula counts partitions of $w\widehat\lambda-\widehat\mu$
into positive coroots, with sign $(-1)^{\ell(w)}$ and degree equal to
the number of parts.
If $w=s_{i_1}\cdots s_{i_r}$ is reduced, its displacement is
\begin{equation}\label{displacement}
 t_w=\widehat\lambda-w\widehat\lambda
     =\sum_{a=1}^{r} b_{i_a}s_{i_1}\cdots s_{i_{a-1}}\eps_{i_a},
 \qquad v_w=\zeta-t_w .
\end{equation}
The expression telescopes and each of the roots in the sum is positive.
At the first occurrence of $s_i$ the root being subtracted has
$\eps_i$-coefficient one, since the prefix avoids $i$.
If $b_i>m_i$, then $v_w$ has a negative coordinate. Hence only
$w\in W_J$ can contribute. All their partitions are supported on
$I$, since $t_w$ is supported on $J$ and positive roots have
nonnegative coordinates. This is the active-set reduction of
\cite[Propositions~1--2]{L}. Lusztig's formula \cite{Lu} becomes
\begin{equation}\label{eq:weyl}
 \coef{k}K(q)=\sum_{w\in W_J}(-1)^{\ell(w)}|\cP_k(v_w)|.
\end{equation}
In degree $H$ only the all-simple partition of $\zeta$ contributes.

Project $\lambda,\mu$ to weights of $\Psi=(\Phi_I)^\vee$ by keeping
their Dynkin labels on $I$. Use the same symbols for the projections.
Their difference in simple roots is still $\zeta$, and
\[
 v_w=w(\lambda+\rho_\Psi)-(\mu+\rho_\Psi)\qquad(w\in W_I),
\]
where $\rho_\Psi$ is half the sum of $\Psi^+$. In particular
\eqref{displacement} for $w\in W_J$ requires only $\mathcal D_J$.

\subsection{Allowed cancellations}
For each $k$, form a bipartite graph $G_k$ with vertices
$(w,P_0)$, $w\in W_J$, $P_0\in\cP_k(v_w)$. The two sides are the
even and odd Coxeter lengths. For a strong Bruhat cover $w\cov u$
join $(w,P_0)$ and $(u,Q_0)$ if $P_0$ can be changed to $Q_0$ by a
sequence of moves
\begin{equation}\label{lower}
 \gamma\longmapsto\gamma-\eps_i\in\Psi^+,\qquad i\in J,
\end{equation}
each on one occurrence. The intermediate multisets need not be vertices.
Equivalently, the occurrences admit a bijection under which each
target part is reachable from its source part, allowing unchanged parts.

The difference between the two side sizes is \eqref{eq:weyl}. A matching
covering the odd vertices would suffice for nonnegativity. We will cover
all the even vertices over $w\ne1$ as well. The stronger conclusion
puts every survivor in the single, unsigned set $\cP_k(\zeta)$.

\subsection{An exact complex supported on the graph}

We first record the finite-dimensional form of the exact-sequence matching argument
of Ford and Levinson \cite[Prop.\ 5.8]{FL}.

\begin{lemma}\label{lem:matching}
Let $C^0\to C^1\to\cdots\to C^d$ be a complex of finite-dimensional
vector spaces with chosen bases, exact in degrees $r>0$. Connect basis vectors of
consecutive degrees wherever the differential has a nonzero coefficient. There is a
matching covering all basis vectors in positive degrees.
\end{lemma}
\begin{proof}
In each basis $B_r$ choose $S_r$ such that $d^r(S_r)$ is a basis of $\im d^r$, with
$d^d=0$. For $0\le r<d$ we have
\[
    C^{r+1}=\im d^r\oplus\operatorname{span}(S_{r+1})
\]
by exactness at $r+1$. Projecting along the second summand gives an invertible
submatrix of $d^r$ with columns $S_r$ and rows $B_{r+1}\setminus S_{r+1}$. A nonzero
determinant term pairs those columns and rows. The pairs for consecutive maps are
disjoint and cover precisely the required positive degrees, together with $S_0$.
\end{proof}

\begin{proposition}\label{prop:full}
In every degree, $G_k$ has a matching covering all vertices over
$w\ne1$.
\end{proposition}
\begin{proof}
Let $G$ be simply connected semisimple over $\mathbb C$ with root system $\Psi$. Take
the \emph{negative} Borel $B$ and $X=G/B$. Let $\g,\bb$ be
the corresponding Lie algebras, and $\nn^-$ the nilradical of $\bb$. Let $\mathcal
L_\mu=G\times^B\mathbb C_\mu$. Set
\[
 E=\mathbb C_\mu\otimes \Sym^k(\g/\bb),\qquad
 \mathcal E=G\times^B E=\mathcal L_\mu\otimes\Sym^k TX.
\]
Broer's vanishing theorem \cite{Broer}, in the form of \cite[Theorem~3.5]{Hague},
gives $H^r(T^*X,\pi^*\mathcal L_\mu)=0$ for $r>0$, since $\mu$ is dominant. In the
positive Borel convention of \cite{Hague}, write $w_I$ for the longest element of
$W_I$,
use the dominant weight $-w_I\mu$ with fibre of weight $w_I\mu$, and conjugate by
$w_I$. The projection $\pi:T^*X\to X$ is affine and $\pi_*\pi^*\mathcal
L_\mu=\bigoplus_{j\ge0}\mathcal L_\mu\otimes\Sym^j TX$. Each summand is a retract, so
$H^r(X,\mathcal E)=0$ for $r>0$.

Apply the Bernstein--Gelfand--Gelfand (BGG) computation of homogeneous bundle
cohomology \cite[Prop.\ 2.8 and pp.\ 10--12]{LQ}. With
$w\cdot\lambda=w(\lambda+\rho_\Psi)-\rho_\Psi$, it gives
\[
 C^r=\bigoplus_{\ell(w)=r}E[w\cdot\lambda],\qquad
 H^r(C^\bullet)\simeq\operatorname{Hom}_G(L_\lambda,H^r(X,\mathcal E)).
\]
Here $L_\lambda$ is the simple module of highest weight $\lambda$,
$E[\eta]$ denotes the $\eta$-weight space and $w$ runs over $W_I$.
To see the direction of the maps, restrict the BGG resolution of $L_\lambda$ to
$\nn^-$. A Verma module $M_{w\cdot\lambda}$ becomes free with one generator of weight
$w\cdot\lambda$. Taking weight-preserving $\nn^-$-module maps into $E$ gives the
displayed summand, reversing the arrows. Root-vector monomials in this weight space
are indexed by partitions
of $v_w$. All summands outside $W_J$ vanish by the active-set reduction.
Thus the vertices of $G_k$ index a homogeneous basis of $C^\bullet$.

Only strong covers $w\cov u$ occur in its differential. The corresponding map is the
action of an element of $U(\nn^-)$ of weight $u\cdot\lambda-w\cdot\lambda$. Write it
as a linear combination of homogeneous words in simple lowering operators $f_i$. The
weight difference is supported on $J$, so only these indices occur. Each $f_i$ kills
the character factor and acts by a derivation on the symmetric power. On a root
vector of $\g/\bb$ it gives zero or a multiple of the vector for
$\gamma-\eps_i\in\Psi^+$. In particular the Cartan term for $\gamma=\eps_i$ dies in
the quotient. A nonzero coefficient requires at least one sequence of the stated
moves. Hence the coefficient graph is a subgraph of $G_k$. Lemma~\ref{lem:matching}
finishes the proof.
\end{proof}

\subsection{A test on identity partitions}\label{sec:test}
Order the partitions of $\cP_k(\zeta)$ in any fixed way. For the
vertex $x=(1,P_0)$ let $A_x$ consist of all even vertices over
nonidentity elements and all earlier identity vertices. For a set $D$ of
even vertices let $N(D)$ be its set of odd neighbors. Our test is
\begin{equation}\label{eq:certificate}
\begin{aligned}
 P_0\in\cS_k\quad\Longleftrightarrow\quad&
 \text{there exist }D\subseteq A_x\text{ and a bijection }
 \varphi:D\longrightarrow N(D\cup\{x\})\\[-2pt]
 &\text{such that }\{v,\varphi(v)\}\text{ is an edge for every }v\in D.
\end{aligned}
\end{equation}
An isolated vertex uses $D=\varnothing$. A partition counts once,
regardless of how many certificates it has.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For even vertices $A$, let $\rk(A)$ be the maximum number that can be matched to the
odd side. We claim $P_0\in\cS_k$ exactly when adding $x$ to $A_x$ leaves this number
unchanged.

Given a certificate, take a maximum matching on $A_x\cup\{x\}$. Replace all pairs
ending in $N(D\cup\{x\})$ by the pairs of $\varphi$. This cannot reduce the size, and
the result uses only $A_x$. Conversely, start from a maximum matching on $A_x$ and
search from $x$ along alternating paths. If the size cannot increase, every reached
odd vertex is matched. Let $D$ be their matched partners. All neighbors of
$D\cup\{x\}$ were reached, and the matching restricts to the required bijection.

First match the even nonidentity vertices, which is possible by
Proposition~\ref{prop:full}. Then process identity vertices in order. Whenever the
maximum size increases, augment from the new vertex by reversing an alternating path
to a free odd vertex. Such a path must exist, since a failed search gives the
certificate just proved. All previously matched even vertices stay matched. At the
end a maximum matching covers every odd vertex by Proposition~\ref{prop:full}. The
omitted identity vertices correspond exactly to $\cS_k$, so \eqref{eq:weyl} gives
\eqref{eq:positive}.
\end{proof}

\lead{A refinement by connected components}Each edge preserves the multiset of
restrictions of its parts to $I\setminus J$, including zeros. The matching in
Proposition~\ref{prop:full} therefore works separately for every such multiset, even
for each connected component of $G_k$. Exchanging endpoints of the matching and
fixing the survivors gives a degree-preserving sign-reversing involution off the
fixed points. Ordering the searches makes this algorithm deterministic.

\lead{Computation}A breadth-first search per even vertex takes $O(|V|(|V|+|E|))$ time
on the explicit graph. Each possible edge can be tested by bipartite matching on $k$
occurrences using root reachability. The graph can be large relative to the input.
Only the proof uses representation theory. The test itself uses finite root
arithmetic and alternating paths.
To specify an order from unlabelled data, take the lexicographically
least encoding of $\mathcal D_J$ over all node labellings, recording
the matrix row by row and putting zero for unrecorded $b_i$. Sort roots
by their coordinate vectors and partitions by the resulting multiplicity
vectors. This gives a rule on the chosen model of the data.

\lead{Why an order appears}
In type $A_3$ take $\lambda=\omega_1^\vee+\omega_3^\vee$, $\mu=0$.
Then $m=(1,1,1)$ and $J=\{2\}$. The two identity partitions of size two
are
\[
 P_1=\{\eps_1+\eps_2,\eps_3\},\qquad
 P_2=\{\eps_1,\eps_2+\eps_3\}.
\]
Both are joined to the unique odd vertex $(s_2,\{\eps_1,\eps_3\})$.
If $P_1$ comes first, $D=\{(1,P_1)\}$ certifies $P_2$.
Diagram reversal exchanges the identity vertices and fixes their common
neighbor. No matching covering that neighbor can be equivariant under the
reversal. The number counted is independent of the order, even though
the survivor itself depends on it.

\section{First changes under dominant translation}\label{sharp}
We now prove Theorem~\ref{first}. Translation fixes $C$, $m$ and $H$,
and increases $b_i$ by $\tau_i$. The polynomial and the interval have
different reasons for being monotone.

\subsection{The polynomial and the first differential}
Let $V_k=(\Sym^k(\g/\bb))[\zeta]$, with the supported Lie algebra of
Section~\ref{sec:matching}. Write $f_i^-$ for the negative simple root
operator corresponding to $\eps_i$. The complex in the proof of
Proposition~\ref{prop:full} gives
\begin{equation}\label{eq:kernel}
 \coef{k}K(q)=\dim\left\{v\in V_k:(f_i^-)^{b_i}v=0
                                    \text{ for every }i\in I\right\}.
\end{equation}
Indeed its Euler characteristic is \eqref{eq:weyl}, and its only
possible cohomology is the kernel in degree zero. The map to the
$s_i$-summand is induced by the Verma embedding of highest weight
$\lambda-b_i\eps_i$. The weight $-b_i\eps_i$ subspace of $U(\nn^-)$
is spanned by $(f_i^-)^{b_i}$, so the map is its action up to a
nonzero scalar. The character factor changes the weight labels and
is killed by $f_i^-$. This identifies the degree-zero space with the
same $V_k$ before and after translation. Increasing the exponents
can only enlarge the common kernel, proving $\Delta g_r\ge0$.

If $J_\tau=\varnothing$, $\mathcal D_J$ is unchanged and
Theorem~\ref{thm:main} applies. Otherwise put $d=d_J$. The new active set
is contained in $J$, so we may use the old $W_J$ for both Weyl sums.
A reduced word contributing a change must contain a moved letter.
By \eqref{displacement}, for such a word
\[
 \htc(t_w)\ge d+\ell(w)-1,\qquad
 \htc(t_w^{\rm new})\ge d+\ell(w).
\]
A partition of $v_w$ has at most $H-\htc(t_w)$ parts. No term can
therefore change above degree $H-d$. In degree $H-d$ the only changes
come from the old $s_i$-terms with $i\in J_\tau$ and $b_i=d$.
Each has a unique all-simple partition of $\zeta-d\eps_i$, appearing
with sign $-1$. Its disappearance increases the coefficient by one.
This proves \eqref{firstchange} for $g$.

\subsection{Representatives of the interval}
To count individual alcoves we use the quantum Bruhat graph of $W$ and
the criterion of \cite[Theorem~4.2]{S}. The graph has directed edges $w\to ws_\beta$
for $\beta>0$ of length change $+1$ and weight $0$, or length change
$1-2\htc(\beta^\vee)$ and weight $\beta^\vee$. Write
$\wt(x\Rightarrow y)$ for the weight of a shortest directed path from
$x$ to $y$, and $p(w)=\wt(w\Rightarrow1)$. The shortest weight is coefficientwise
minimal among all such path weights by \cite[Proposition~3.4]{S}.

\begin{lemma}\label{lem:cost}
The interval is the image under \eqref{alcove} of the labels satisfying
\begin{equation}\label{cost}
 F_T\ge0\text{ on }\Phi^+,\qquad
 \mu+p(u)+p(v)\le\nu\le\lambda .
\end{equation}
\end{lemma}
\begin{proof}
Every vertex has a lift by Lemma~\ref{budget}. Reading the prefix
backwards yields paths from $u,v$ to $1$ of combined weight $\nu-\mu$.

For the converse, change the base alcove to $A^+$ by applying $w_0$ to
all alcoves. In the extended affine Weyl group represent the label by
\[
 x=w_0u t_\nu v^{-1}=(w_0uv^{-1})t_{v\nu}.
\]
All representatives in a given interval have the same component modulo
$W_{\aff}$. Removing the common length-zero right factor fixing $A^+$
identifies their order with the order on the transformed alcoves.
The length functional of \cite[Definition~2.2]{S} at $v\beta$ is precisely
$F_T(\beta)$, so $v$ is length positive. For $w_0t_\mu\le x$ use the datum
$(1,\varnothing)$ and witness $v$ in \cite[Theorem~4.2]{S}. The required
inequality is
$\mu+p(v)+\wt(w_0\Rightarrow w_0u)\le\nu$.
The last weight equals $p(u)$ by reversing paths and multiplying on the left
by $w_0$. For $x\le w_0t_\lambda$ use $(v,\varnothing)$ and witness $1$.
Both weights vanish since $1\Rightarrow v$ and $w_0u\Rightarrow w_0$
admit ascending Bruhat paths. This proves \eqref{cost}.
\end{proof}

An alcove in the interval may also have admissible labels outside
\eqref{cost}. Even within \eqref{cost}, we must still identify labels
by \eqref{same}.

\begin{corollary}[A direct order test]\label{cor:order}
Let $Y\in\I(\mu,\lambda)$ and fix $T=(\nu,u,v)$ satisfying \eqref{cost}.
Then $\A(T)\le Y$ precisely when $Y$ has a representative $U=(\eta,s,t)$
satisfying \eqref{cost} and
\begin{equation}\label{two}
 \nu+\wt(s\Rightarrow u)+\wt(t\Rightarrow v)\le\eta .
\end{equation}
\end{corollary}
\begin{proof}
Sufficiency follows from \cite[Theorem~4.2]{S} with datum
$(v,\varnothing)$ and witness $t$, since
$\wt(w_0u\Rightarrow w_0s)=\wt(s\Rightarrow u)$.
For necessity, lift a saturated chain from $\A(T)$ through $Y$ to the
top, starting at this $T$. Read backwards from $Y$ to obtain two paths
of combined weight $\eta-\nu$, giving \eqref{two}. Appending shortest
paths from $u,v$ to $1$ gives $\mu+p(s)+p(t)\le\eta$.
Uniqueness at the top gives $\eta\le\lambda$.

All these tests use only \eqref{data}. Reading shortest paths to $1$
backwards proves \eqref{budgeteq} for \eqref{cost} by the same support
argument as in Lemma~\ref{budget}. For endpoints in $W_I$ a path of
simple reflections within $W_I$ exists, so shortest path weights vanish
outside $I$. Reading a shortest path backwards, no new index outside $I$
can enter the support. Thus the weights can be computed within $W_I$.
\end{proof}

\subsection{The first splitting of an alcove}
\begin{proof}[Proof of Theorem~\ref{first} for the interval]
Replacing $\nu$ by $\nu+\tau$ preserves \eqref{cost} and the corank
\begin{equation}\label{corank}
 r=2\sum_j e_j+\len(u)+\len(v),\qquad
 \nu=\lambda-\sum_j e_j\alpha_j^\vee .
\end{equation}
It cannot merge distinct vertices. In fact, if two translated labels
coincide as alcoves, then for $\sigma$ in \eqref{same}, every
$\beta\in\inv(\sigma^{-1})$ satisfies $F_T(\beta)+\pair{\tau}{\beta}=0$.
Both terms are nonnegative, so $\sigma$ fixes $\tau$ by \eqref{support}.
Equation~\eqref{same} holds before translation as well. Choosing one label
per vertex now proves $\Delta f_r\ge0$. When $\Cut_\tau=\varnothing$ apply
Theorem~\ref{main}.

\smallskip
\noindent Consider a single step $\tau=\omega_i^\vee$ with $i\in\Cut$.
Write $L=\lambda_i$ and $d=L+1\le 2m_i-1$.
Take any label satisfying \eqref{cost} after translation at corank $r\le d$.
Subtract $\tau$ from its coweight to get $T=(\nu,u,v)$. Only the
$F$-inequalities involving $\alpha_i$ need checking.

For $\beta=\sum_j c_j\alpha_j>0$ with $c_i>0$, apply the argument
of Lemma~\ref{strict} through \eqref{minimum} with
$S\setminus\{i\}$ in place of $\Cut$. It uses only $e_j\ge0$,
dominance of $\lambda$, and the inequalities on that subsystem.
If $\gamma$ is simple the bound is $L-2e_i$. Otherwise the first
inequality of \eqref{rootbound} gives $c_i(L-e_i)\ge L-2e_i$,
since $e_i\le\lfloor d/2\rfloor\le L$. Hence
\begin{equation}\label{estimate}
 F_T(\beta)\ge d-2e_i-\len(u)-\len(v)\ge d-r .
\end{equation}
Thus up to this corank the sets of labels agree under translation.
An old identification can split only if some $\beta\in\inv(\sigma^{-1})$
has $c_i>0$, by \eqref{support} and \eqref{same}. For this root we need
$F_T(\beta)=0$. This is impossible for $r<d$.

At $r=d$, equality forces $e_j=0$ for $j\ne i$ and each finite length
to equal its inversion indicator at $\beta$. Any nonidentity factor
must therefore be a simple reflection with $\beta=\alpha_i$.
If both are identity, a nonsimple $\beta$ is also impossible, since then
$\pair{\nu}{\beta}\ge c_i(L-e_i)\ge0$ directly.
Putting $h=\lfloor d/2\rfloor$ and $\eta=\lambda-h\alpha_i^\vee$,
the only possibilities for $T$ are
\[
\begin{array}{c|cc}
 d=2h+1 &(\eta,s_i,1)&(\eta,1,s_i)\\
 d=2h   &(\eta,1,1)&(\eta+\alpha_i^\vee,s_i,s_i).
\end{array}
\]
In the applicable row, both labels meet the coweight bounds in
\eqref{cost} since $p(s_i)=\alpha_i^\vee$ and $m_i\ge h+1$.
For either label $F_T$ vanishes just at $\alpha_i$ among positive roots.
Indeed for $\beta\ne\alpha_i$ the indicators vanish and
$\pair{\nu}{\beta}\ge0$ by the same nonsimple bound or by the Cartan signs.
The two labels agree by $\sigma=s_i$ before translation. They exhaust their
class, since $\inv(\sigma^{-1})\subseteq\{\alpha_i\}$ allows only $1,s_i$.
Each has strictly positive $F$ afterwards. Thus exactly one vertex splits
into two.

Finally decompose $\tau$ into fundamental coweights. A step at a
noncutting wall preserves the poset by Theorem~\ref{main}. Each unit step
increases only the corresponding level. Its first change, while the wall
still cuts, is one corank later than on the preceding step in that direction.
The first step at each moved cutting wall is therefore the only
one in its direction that can contribute at the common minimum $d_{\Cut}$.
Summing the differences gives \eqref{firstchange}.
\end{proof}

\lead{Exact stabilization}
At the $n$th pair the levels are $b_i+n\tau_i$. For the interval,
all moving cuts have disappeared exactly when
$b_i+n\tau_i\ge 2m_i$ for every $i\in\Cut_\tau$.
For the polynomial, all moving active walls have disappeared exactly
when $b_i+n\tau_i\ge m_i+1$ for every $i\in J_\tau$. Until each
condition holds, \eqref{firstchange} gives a strict increase somewhere
on the next step. Once it holds the corresponding data remain unchanged.
This proves \eqref{stabilization} and completes Theorem~\ref{first}.

\section{A local involution for unit active widths}\label{sec:unit}

We return to the signed formula \eqref{eq:weyl}. The global matching
in Theorem~\ref{thm:main} can be replaced by a rule on a single
partition when $m_i=1$ for all $i\in J$. Inactive widths are unrestricted.
Fix orders on nodes and on positive roots.
\begin{theorem}\label{thm:unit}
If $m_i=1$ on $J$, the two steps below give a degree-preserving
involution on the signed partitions. Every nontrivial pair has opposite
signs and differs by a single move \eqref{lower}. All fixed points lie
over the identity.
\end{theorem}

\subsection{Signed states and parent choices}
Here $b_i=1$ on $J$. The only contributing Weyl elements are products over
independent subsets $D$ of $J$. Indeed, after a prefix of commuting reflections with
index set $T$, the first letter $s_j$ failing to commute subtracts
\[
    \eps_j+\sum_{i\in T}(-C_{ij})\eps_i,\quad
    C_{ij}=\pair{\eps_j}{\eps_i^\vee}.
\]
This uses an additional unit in a coordinate already exhausted. Later terms only
subtract positive roots, and a commuting prefix cannot repeat a letter in a reduced
word. Thus a signed state is $(D,\pi)$, where $\pi$ partitions $\zeta-\sum_{i\in
D}\eps_i$, with sign $(-1)^{|D|}$. Call the nodes of $D$ missing. Every other active
node occurs just once.

Each component of the support forest contains an inactive node. Otherwise the sum
$\eta$ of its simple roots would satisfy
$\pair{\eta}{\eps_i^\vee}=-\pair{\mu}{\eps_i^\vee}\le0$ throughout the component,
contradicting $(\eta,\eta)>0$. In each component of $J$ choose a top node adjacent to
an inactive node and select such a neighbor as its parent. The other active nodes
take their next neighbor towards the top as parent. Denote the tops by $R$ and the
parent of $i$ by $p(i)$.

A missing $i$ may be added to any part $\gamma$ containing $p(i)$, replacing it by
$\gamma+\eps_i$ and removing $i$ from $D$. Such a part exists by independence, and
the pairing with $\eps_i^\vee$ is negative. Conversely a present $i$ is
\emph{removable} if it has no missing neighbor, its part contains $p(i)$, and
subtraction of $\eps_i$ leaves a positive root. Removing it puts $i$ into $D$. Call a
node eligible if missing or removable.

\begin{lemma}
A move preserves the full set of eligible active nodes.
\end{lemma}
\begin{proof}
It suffices to consider addition at $i$. Its neighbors were ineligible before the
move. The part $\gamma$ contains no neighbor of $i$ besides $p(i)$ by connectedness
of root support in a tree. Hence no active child of $i$ becomes removable. An active
parent cannot be removed either, since its own parent would have to occur in the same
part, and removal would disconnect the support.

For a nonadjacent active $j$ in the same part only the root test needs care. If
$\gamma-\eps_j$ is a root, it still contains $p(i)$ and admits addition of $\eps_i$.
Conversely, take root vectors $e_\beta$ in $\g$ and put
$e_i=e_{\eps_i}$, $f_j=e_{-\eps_j}$. If $\gamma+\eps_i-\eps_j$ is a root, then
$[f_j,[e_i,e_\gamma]]\ne0$ by the root-space bracket rule. Since $[f_j,e_i]=0$, the
Jacobi identity gives $[f_j,e_\gamma]\ne0$. Here $\gamma\ne\eps_j$ since it contains
$p(i)\ne j$. Thus $\gamma-\eps_j$ is a positive root. The moved node itself stays
eligible.
\end{proof}

\lead{The root test}Connectedness alone cannot replace the subtraction test. For
instance, in $\Psi=B_2$ with $\eps_1$ long, the root $\eps_1+2\eps_2$ cannot lose
$\eps_1$, because $2\eps_2$ is not a root.

\subsection{The rule for repeated parts}
\begin{proof}[Proof of Theorem~\ref{thm:unit}]

\emph{Step one.} Toggle the first eligible node outside $R$ if any. Its parent is
active, so there is just one parent-bearing part. The lemma ensures that the inverse
move uses the same node. All states left for the second step have missing set
contained in $R$.

\emph{Step two.} Let $U\subseteq R$ be the eligible set. Temporarily remove all
present labels in $U$. This yields a base partition $P_0$ independent of removal
order, by the lemma and subtraction of the specified coordinates. Each $i\in U$ can
be missing or assigned to any copy of a base root containing $p(i)$. All choices can
be made together since the tops are pairwise nonadjacent. Conversely, deleting the
labels recovers the base types. Copies with the same base root are indistinguishable.

For any base root $\gamma$ at most three different labels can be assigned to it. In
fact let $T$ consist of these labels. All pairings with $\gamma$ are negative in both
directions. Orthogonality of the labels and integrality give
\[
 |T|\le \sum_{i\in T}\pair{\gamma}{\eps_i^\vee}\pair{\eps_i}{\gamma^\vee}
 =4\frac{\|\operatorname{proj}_{\operatorname{span}\{\eps_i:i\in T\}}\gamma\|^2}
         {\|\gamma\|^2}<4.
\]
The inequality is strict because $\gamma$ has nonzero support outside $U$.

For each label $i\in U$ choose the first allowed base type as its preferred type.
Freeze any label already placed on a different type. Each remaining label is free and
either missing or on its preferred type. Treat types in order, using the first one on
which a move is possible. Fix a type with $n$ copies and $t\le3$ free labels
preferring it. Skip it if $t=0$.
\begin{enumerate}
\item If a frozen label occurs, distinguish the copy carrying the least frozen label.
Toggle the first free label that is missing or on this copy, if any.
\item Without frozen labels, a state is a set partition of the present labels into at
most $n$ nonempty blocks. For $n=1$, move the first label between absence and the
unique copy.
\item Still without frozen labels, for $n\ge2$ and $n\ge t$, toggle the first missing
or singleton label between absence and its own block, if possible. A missing label
guarantees an available copy.
\item In the remaining case $n=2,t=3$, number the labels in order. A bar separates
occupied copies. The following seven pairs cover all fourteen states.
\[
\begin{array}{lll}
 \varnothing\leftrightarrow 1 & 12\leftrightarrow 123 & 13\leftrightarrow3\\
 23\leftrightarrow 2 & 1\mid2\leftrightarrow13\mid2 & 2\mid3\leftrightarrow12\mid3\\
 1\mid3\leftrightarrow23\mid1. &&
\end{array}
\]
\end{enumerate}
Each pair changes one label, keeping the base, preferred types, and frozen
assignments fixed. Thus the first applicable type stays the same, proving
involutivity. If no move applies, all labels are present. Each move toggles one
generator of a commuting product and lowers
or raises one occurrence. It preserves the number of parts. This proves
the theorem.
\end{proof}
Consequently we have the local rule
\[
 K(q)= \sum_{\substack{\pi\text{ partitions }\zeta\\
                  (\varnothing,\pi)\text{ fixed}}} q^{|\pi|}.
\]

\newpage
\subsection{A forest formula and two examples}
If all supported widths equal one, choose an inactive root vertex in each Dynkin tree
and direct the parent choices towards it. A part is exactly the sum over a connected
set of nodes. Indeed, connected sets can be built by adjoining one neighbor at a time
with negative pairing. Partitions thus correspond to sets $B$ of cut edges in the
forest. Each parent occurs just once, so the first step can be used for all active
nodes. For an identity partition the active node $i$ is removable precisely if its
parent edge is retained and all its child edges are cut. With $c$ components this
gives
\[
 K(q)=
 \sum_{\substack{B\subseteq E_{\rm forest}\\
 \text{each active node with retained parent edge}\\
 \text{has a retained child edge}}}q^{c+|B|}.
\]

\lead{Two adjacent active nodes}
In $A_4$ take $\lambda=(3,0,0,3)$, $\mu=(0,1,1,0)$. Then
$m=(2,1,1,2)$ and $J=\{2,3\}$. Choose $p(2)=1$, $p(3)=2$.
Writing $[a,b]=\eps_a+\cdots+\eps_b$, the nonsimple parts of the
four fixed partitions are respectively
\[
 \{[1,4]\},\qquad \{[2,4]\},\qquad \{[3,4]\},\qquad \varnothing .
\]
Indeed, if $2,3$ occur together, step one requires their part to reach
$4$. If they occur separately, step two rules out $[1,2]$.
Filling in the simple parts gives $K(q)=q^3+q^4+q^5+q^6$.

\lead{Three labels on two copies}
Let $\vartheta=\omega_2^\vee=\eps_1+2\eps_2+\eps_3+\eps_4$ in $D_4$,
with central node $2$. Take $\lambda=2\vartheta$, $\mu=\vartheta$.
The single part $\vartheta$ loses no leaf and contributes $q$.
Otherwise two parts carry one central node each. Leaves on neither
of these parts are singletons. With no attached leaves we obtain
$q^5$. With two attached leaves, the fixed states put both on the
same copy, giving $3q^3$. One or three attached leaves give no fixed
state. Thus $K(q)=q+3q^3+q^5$. Section~\ref{sec:orth} treats all
multiples of this pair.

\section{A path formula for orthogonal active roots}\label{sec:orth}
There is a second way to avoid building $G_k$. Suppose
$C_{ij}=0$ for distinct $i,j\in J$. Widths on $J$ can now be
arbitrarily large. We group together the roots that have the same
coordinates off $J$, the information preserved by \eqref{lower}.

\subsection{Seven possible blocks}
Set $O=I\setminus J$. The only positive roots supported on $J$ are the
simple roots $\eps_i$ for $i\in J$. For every nonzero restriction $z$
that occurs, form the block
\[
 R_z=\{\gamma\in\Psi^+:\gamma|_O=z\},\qquad
 h_i(z)=\max_{\gamma\in R_z}\pair{\gamma}{\eps_i^\vee}\quad(i\in J),
\]
where the restriction uses simple-root coordinates. Write
$a(\gamma)=(\pair{\gamma}{\eps_i^\vee})_{i\in J}$.

\begin{lemma}\label{lem:blocks}
For $h=h(z)$ the map $a$ is a bijection from $R_z$ onto
\[
 B_h=\prod_{i\in J}\{h_i,h_i-2,\ldots,-h_i\},\qquad
 s=\sum_{i\in J}h_i\le3.
\]
Consequently, after removing zeros and permuting coordinates, $h$
has one of the seven forms in Table~\ref{tab:blocks}.
\end{lemma}
\begin{proof}
Within a block a difference $\sum_{i\in J}c_i\eps_i$ changes $a$ by
$2c$, proving injectivity and fixing all parities. The reflections in
$J$ flip signs independently and preserve the block because $z\ne0$.
By the root-string property any nonnegative vector in the image can be
reduced, two units at a time, to the unique vector with coordinates zero
or one in its parity class.

The reverse process has at most one next step. If $a(\gamma)\ge0$
and both $\gamma+\eps_i$ and $\gamma+\eps_j$ are roots for $i\ne j$,
then
\[
 (\gamma+\eps_i,\gamma+\eps_j)
 =\|\gamma\|^2+(\gamma,\eps_i)+(\gamma,\eps_j)>0.
\]
The root-string property would make $\eps_i-\eps_j$ a root.
Thus the nonnegative vectors lie on a single ascending chain, whose
last root $\gamma_*$ attains every coordinate maximum. Lowering any
coordinate with value at least two, followed by independent sign
changes, fills $B_h$.

Since $z\ne0$, $\gamma_*$ lies outside the span of the orthogonal
active roots. Projecting onto that span gives
\[
 4>\sum_{i\in J}h_i^2\frac{\|\eps_i\|^2}{\|\gamma_*\|^2}
  =\sum_{i\in J}h_i\pair{\eps_i}{\gamma_*^\vee}
  \ge\sum_{i\in J}h_i .
\]
The final inequality follows from integrality whenever $h_i>0$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{The seven block types. Write $X=x^h=\prod_i x_i^{h_i}$.
In the last row the product runs over $h_i>0$.}
\label{tab:blocks}
\renewcommand{\arraystretch}{1.7}
\begin{tabular}{@{}cll@{}}
\toprule
$s$ & Nonzero entries of $h$ & $H_h(u,x)$\\
\midrule
$0,1$ & $\varnothing,\ (1)$
  & $\displaystyle\frac{1}{1-uX}$\\[3pt]
$2$ & $(2),\ (1,1)$
  & $\displaystyle\frac{1}{(1-uX)(1-u^2)}$\\[3pt]
$3$ & $(3),\ (2,1),\ (1,1,1)$
  & $\displaystyle\frac{1+u^3 X}{(1-uX)(1-u^4)
                         \prod_{i:h_i>0}(1-u^2x_i^2)}$\\[4pt]
\bottomrule
\end{tabular}
\end{table}

\subsection{The counting rule}
Write $L_i=b_i-1$ and $M_i=L_i-(Cm)_i$ on $J$. These are the labels
of $\lambda$ and $\mu$ on $J$, so both are nonnegative and recoverable
from $\mathcal D_J$. Order the blocks arbitrarily.

\begin{theorem}\label{thm:path}
For pairwise orthogonal active roots, $\coef{k}K(q)$ is the number
of choices and paths satisfying the following three conditions.
\begin{enumerate}
\item Choose $0\le t_i\le m_i$ copies of each $\eps_i$, $i\in J$.
For each block choose a monomial $u^{n_z}x^{p(z)}$ in
$H_{h(z)}(u,x)$ by expanding each denominator as a geometric series
and choosing one numerator term. Count distinct choices separately.
\item Require $\sum_z n_z z=m|_O$ and
$\sum_i t_i+\sum_z n_z=k$.
\item Start at $v=M+2t$. For each successive block with $p=p(z)$
replace the coordinates independently by
\begin{equation}\label{eq:cg}
 v'_i\in\{|v_i-p_i|,\,|v_i-p_i|+2,\ldots,v_i+p_i\}.
\end{equation}
Require the final vector to be $L$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\chi_d(x)=x^d+x^{d-2}+\cdots+x^{-d}$. The generating function
of a multiset from a block is
\begin{equation}\label{eq:character}
 F_h(u,x)=\prod_{a\in B_h}(1-ux^a)^{-1}
  =\sum_{n,p} \bigl([u^nx^p]H_h(u,x)\bigr)u^n
                          \prod_{i\in J}\chi_{p_i}(x_i).
\end{equation}
The first equality defining $F_h$ uses Lemma~\ref{lem:blocks}.
Appendix~\ref{app:certificate} proves the second equality by finite
Laurent polynomial identities.

Fix $t$ and the block sizes satisfying condition two. Set
$D=M+2t$ and $F=\prod_z([u^{n_z}]F_{h(z)}(u,x))$.
The terms of \eqref{eq:weyl} correspond to subsets $U\subseteq J$,
with targets $\zeta-\sum_{i\in U}b_i\eps_i$.
After removing the $t_i$ simple parts, the required pairing in direction
$i$ is $L_i-D_i$ if $i\notin U$ and $-L_i-D_i-2$ if $i\in U$.
These pairings and the outside coordinates determine the target
uniquely. Since $F$ is invariant under inverting each variable, we
may replace the second exponent by $L_i+D_i+2$ independently for
each $i\in U$. Summing over $U$ gives the contribution
\begin{align*}
 [x^L]\, F\prod_i(x_i^{D_i}-x_i^{-D_i-2})
   &=[x^L]\prod_i(1-x_i^{-2})\left(F\prod_i\chi_{D_i}(x_i)\right).
\end{align*}
Now apply \eqref{eq:character} and the elementary identity
$\chi_v\chi_p=\sum_{j=0}^{\min(v,p)}\chi_{v+p-2j}$.
The expression in parentheses counts the successive choices in
\eqref{eq:cg}. Since $(1-x^{-2})\chi_d=x^d-x^{-d-2}$ and $L_i\ge0$,
only paths ending at $L$ survive. No target before cancellation can
use more than $m_i$ simple parts in direction $i$.
\end{proof}

\subsection{An infinite family in type \texorpdfstring{$D_4$}{D4}}
Return to $\vartheta=\omega_2^\vee$ and take
$\lambda=2r\vartheta,\ \mu=r\vartheta$ for $r\ge1$.
The active set consists of all three leaves and $L=M=0$.
The eight roots $\eps_2+\sum_{i\in U}\eps_i$, $U\subseteq J$, have
$z=1$ and $h=(1,1,1)$. The only remaining block is $\{\vartheta\}$,
with $z=2$ and $h=0$.

Choose $l$ copies of $\vartheta$. In the other block take $f,d,c_i$
powers from the factors for $uX,u^4,u^2x_i^2$, respectively. Let
$e\in\{0,1\}$ specify the numerator term and put $c=\sum_i c_i$.
The outside coordinate gives $2l+f+4d+2c+3e=2r$, hence $f=2a+e$
for $a\ge0$. A path from $2t$ to zero is then unique if
$t_i=a+e+c_i$ for every $i$, and impossible otherwise. Thus
\[
 r=l+a+2e+2d+c,\qquad k=l+5a+7e+4d+3c.
\]
Summing these choices and adding the term for $r=0$ gives
\begin{equation}\label{eq:d4}
 \sum_{r\ge0}K^{D_4}_{2r\vartheta,r\vartheta}(q)\,z^r
  =\frac{1+z^2q^7}{(1-zq)(1-zq^5)(1-z^2q^4)(1-zq^3)^3}.
\end{equation}
For $r=1$ we recover the local count in Section~\ref{sec:unit}.
For $r=2$ we obtain $q^2+4q^4+7q^6+q^7+3q^8+q^{10}$.

\section{Comparisons across types}\label{sec:examples}
\subsection{A nonsimply laced example}
Take $\Phi=B_2$ with $\alpha_1$ long and $\mu=(0,0)$, $m=(1,1)$.
In $F_4$ take $\mu'=(1,0,1,1)$, $m'=(0,1,1,0)$ in Bourbaki order.
The upper labels are $(0,1)$ and $(0,0,2,0)$ respectively. Matching
$(1,2)$ to $(2,3)$ gives
\[
 C_{I,I}=\begin{pmatrix}2&-2\\-1&2\end{pmatrix},
 \qquad m|_I=(1,1),\qquad \Cut=J=\{1\},\qquad b_1=1
\]
in the $B_2$ numbering. The level at the second supported node is $2$ in
$B_2$ and $3$ in $F_4$. The corresponding wall just touches one box
and misses the other. Neither level enters \eqref{data}.
Both intervals have rank sizes $(1,4,5,3,1)$ and $27$ covers.
In the common supported coordinates the cancellation is
\[
  (1,\{\eps_1+\eps_2\})\longleftrightarrow(s_1,\{\eps_2\}).
\]
The partition $\{\eps_1,\eps_2\}$ survives, giving $K(q)=q^2$.

\newpage
\subsection{One isomorphism and one matching in \texorpdfstring{$D_5$ and $E_6$}{D5 and E6}}
The pairs from \cite[pp.~2--3]{L} in Bourbaki numbering are
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{cll}
\toprule
 & \text{lower coweight} & \text{upper coweight}\\ \midrule
 D_5 & \omega_3^\vee+\omega_5^\vee & \sum_{j=1}^4\omega_j^\vee\\
 E_6 & \omega_4^\vee+\omega_5^\vee+\omega_6^\vee
      &\sum_{j=1}^4\omega_j^\vee\\
\bottomrule
\end{array}
\]
In the order $1,2,3,4,5$ for $D_5$ and $1,3,4,2,5$ for the support in
$E_6$, the two examples have
\[
 m=(2,3,3,2,1),\qquad \delta=(2,4,4,2,1),\qquad b|_I=(2,2,2,2,1).
\]
All five walls are active. Here \eqref{transport} admits a particularly simple
form. Write $X=\mu+\kappa+wA^+$ with $\kappa\in Q^\vee$ and $w\in W(D_5)$,
uniquely by simple transitivity. If $\sigma$ is the indicated based
identification, the map is
\[
 X\longmapsto \mu'+\sigma(\kappa)+\sigma(w)(A')^+ .
\]
Indeed $w=uv^{-1}$, $\kappa=u\nu-\mu$, and the simple pairings of $\mu$
agree with those of $\mu'$ on the support. Thus the displayed formula
follows by applying the letters of $u$ successively.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.08cm,y=.85cm,font=\small,
  root/.style={circle,draw=teal,line width=.8pt,fill=ice,inner sep=0pt,minimum size=16pt,text=ink},
  bond/.style={draw=ink,line width=.85pt}]
 \foreach \dx/\type/\a/\b/\c/\d/\e in {0/D_5/1/2/3/4/5,6.1/E_6/1/3/4/2/5}{
  \begin{scope}[shift={(\dx,0)}]
  \node[ink] at (-.95,0) {$\type$};
  \draw[bond] (0,0)--(3,0) (2,0)--(2,1);
  \ifdim\dx pt>0pt
    \draw[muted,dashed,thick] (3,0)--(4,0);
    \node[root,draw=muted,fill=white,text=muted] at (4,0) {$6$};
  \fi
  \foreach \x/\y/\lab in {0/0/\a,1/0/\b,2/0/\c,2/1/\d,3/0/\e}
   \node[root] at (\x,\y) {$\lab$};
  \end{scope}}
\end{tikzpicture}
\caption{The two supported diagrams drawn in corresponding positions.
The rightmost node of $E_6$ has width zero.}
\label{fig:d5}
\end{figure}

The interval has length $22$, with $295\,642$ elements and
$2\,908\,805$ covers. The graph of signed partitions has
$640$ vertices and $1\,159$ edges over all degrees. A matching takes
$271$ pairs and leaves $98$ identity partitions.
Table~\ref{tab:d5} records the individual layers. In degree six the
identity and length-one layers have the same size. There are still
$20$ survivors because of the length-two and length-three layers.

\begin{table}[htbp]
\centering
\caption{The common graph in types $D_5$ and $E_6$.
The last row gives the coefficients of $K(q)$.}
\label{tab:d5}
\small
\setlength{\tabcolsep}{5.4pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Degree $k$&2&3&4&5&6&7&8&9&10&11&Total\\
\midrule
$\ell(w)=0$ &1&11&37&65&72&55&31&13&4&1&290\\
$\ell(w)=1$ &0&8&36&68&72&48&22&7&1&0&262\\
$\ell(w)=2$ &0&3&14&26&22&11&3&0&0&0&79\\
$\ell(w)=3$ &0&1&2&4&2&0&0&0&0&0&9\\
\midrule
$|\cS_k|$ &1&5&13&19&20&18&12&6&3&1&98\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What the two constructions recover}
The supported Cartan matrix, the widths and the positive depths
suffice to transport chains. For the matching graph we can discard
each depth smaller than its width. The intermediate translate in
Figure~\ref{fig:a2} exhibits the resulting loss of information.
Conversely, an interval cannot in general recover the metric. For
$\zeta=\alpha_i^\vee$ with no cut, the interval is a diamond whereas
the segment $P$ has length $\|\alpha_i^\vee\|$ \cite[\S6.1]{L}.
Both constructions pass through the recovered root data. Libedinsky asks for a direct
geometric explanation of how $P$ encodes
local intersection cohomology \cite[\S6.3]{L}. Our arguments leave
this question unanswered.

\clearpage
\appendix
\section{Verification of the seven character identities}\label{app:certificate}
Here we verify \eqref{eq:character} without truncating a power series.
Delete the zero coordinates of $h$ and write $l$ for the number left,
$Y=\prod_{i=1}^l x_i$, $X=x^h$. Define
\[
 \Alt f=\sum_{\sigma\in\{\pm1\}^l}
          \left(\prod_i\sigma_i\right)
          f(x_1^{\sigma_1},\ldots,x_l^{\sigma_l}).
\]
The right side of \eqref{eq:character} is
$\Alt(YH_h)/\Alt(Y)$, since
$\chi_p=(x^{p+1}-x^{-p-1})/(x-x^{-1})$.
Set $P_0=\prod_{a\in B_h\setminus\{h\}}(1-ux^a)$.
The following polynomials give $H_h=F_h P/E$.
\[
\begin{array}{cll}
\toprule
 s & P & E\\
\midrule
 0,1 &P_0 & 1\\
 2   &P_0 & 1-u^2\\
 3   &P_0(1+u^3X)\prod_i(1-u^2x_i^{-2})
     &(1-u^4)\prod_i(1-u^2x_i^2)(1-u^2x_i^{-2})\\
\bottomrule
\end{array}
\]
Both $F_h$ and $E$ are invariant under coordinate inversions. It
therefore suffices to check $\Alt(Y(P-E))=0$. For each monomial
$c\,u^d x^a$ of $P-E$, put $b=a+\mathbf1$. Ignore $b$ with a zero
coordinate. Otherwise add $c\prod_i\operatorname{sgn}(b_i)$ to
the entry indexed by $(d,|b_1|,\ldots,|b_l|)$.
These entries are the coefficients with all $x$-exponents strictly
positive. They determine the alternant by antisymmetry. For $l=0$
this is the ordinary constant-coordinate test.

For example, when $h=(2)$, we have $Y=x$,
$P=(1-u)(1-ux^{-2})$ and $E=1-u^2$. Hence
\[
 Y(P-E)=(u^2-u)(x+x^{-1}).
\]
The terms at exponents $1$ and $-1$ cancel in the alternant in each
degree. The same test works in several variables.

For all seven cases the finite computation uses the following recurrence.
Start the coefficient array of each product at $A(0,0)=1$ and zero
elsewhere. For a factor $1+c\,u^e x^v$ update simultaneously by
\[
 A_{\rm new}(d,a)=A(d,a)+c\,A(d-e,a-v).
\]
After like terms are collected, the numbers of nonzero terms and the
sum of absolute values of the folded entries are as follows.
\[
\begin{array}{lrrrrrrr}
\toprule
 h&\varnothing&(1)&(2)&(1,1)&(3)&(2,1)&(1,1,1)\\
\midrule
 \deg_u P&0&1&2&3&8&12&16\\
 \#\text{ terms in }P&1&2&4&8&24&108&502\\
 \#\text{ terms in }E&1&1&2&2&6&20&68\\
 \text{Residual sum}&0&0&0&0&0&0&0\\
\bottomrule
\end{array}
\]
The function \texttt{certificate} in \texttt{orthogonal.py} performs
these seven exact integer expansions.

\clearpage
\section{Reproducible checks}\label{app:checks}
The programs in \texttt{anc/code/} use Python 3.10 or later and the
standard library. From the root of the source archive, run
\texttt{python -B anc/code/run\_checks.py} to reproduce all checks
and compare the outputs with the records in \texttt{anc/expected/}.
The enumerations in this appendix illustrate the general proofs.
The only finite identities used in a proof are those of
Appendix~\ref{app:certificate} for the orthogonal rule.

\lead{Affine intervals}
For each of $A_1,A_2,B_2,C_2,G_2,A_3,B_3,C_3$ take all
$0\le\mu_i,m_i\le2$ with $\sum_i m_i\le4$ and $\lambda$ dominant.
The program \texttt{check\_intervals.py} with
\texttt{-{}-sweep -{}-order} compares the construction of
Section~\ref{sec:transport} with reduced-word deletion and the
subword criterion. It tests \eqref{two} against reachability for
all ordered pairs. The $975$ intervals contain $57\,142$ vertices,
$195\,509$ covers and $8\,884\,508$ ordered pairs in total.

\lead{Simultaneous translation}
For the same inputs \texttt{check\_joint.py} uses the matrix $C$
for both the affine model of $\Phi$ and the partition model of
$\Phi^\vee$. It independently enumerates the full shifted Weyl orbit
and computes partition counts using the positive coroots of $\Phi$.
For fixed $\Phi,m$ take all distinct comparable pairs of $\mu$ in
this grid, ordered coordinatewise. The program checks both sequences
in Theorem~\ref{first} for all $4\,233$ comparisons. Both objects
are stable in $2\,869$ cases, only the interval changes in $238$,
and both change in $1\,126$. More than one wall attains the first
change in $100$ interval comparisons and $84$ polynomial comparisons.
The same program gives the data of \eqref{a2counts} and the comparison
of $B_2$ with $F_4$.

\lead{The large example}
For Figure~\ref{fig:d5}, \texttt{paper\_example.py} evaluates $502\,915$
labels at interior points of the two fundamental alcoves. It checks that
the resulting equivalence relations coincide, counts lengths by
hyperplanes and verifies every arrow by an actual affine reflection.
Points lie in the orbit of the bottom point and every vertex belongs
to a chain between the endpoints. For each two-step subchain the
program checks that precisely two intermediate vertices occur, giving
$13\,705\,212$ diamonds. Bruhat intervals are thin and their maximal
chains are connected by diamond flips \cite{BW}. Thus closure under
flips verifies completeness in both realizations.

\lead{Root partitions}
Use the partition types $A_1,A_2,B_2,G_2,A_3,B_3,C_3,A_4,D_4,F_4$.
For ranks $1,2,3,4$
use all widths from one to $5,5,3,2$ respectively, and all labels
$\lambda_i=\max(0,(Cm)_i)+e_i$ with $e_i\in\{0,1\}$.
The program \texttt{verify.py} compares \texttt{matching.py} with
the full Weyl sum and checks the certificates in \eqref{eq:certificate}.
The $1\,726$ inputs give $28\,928$ vertices, $7\,526$ matched pairs
and $13\,876$ survivors. The orthogonal and unit rules apply to
$1\,302$ and $872$ of these cases respectively. Separate tests in
\texttt{unit.py} check the involution on $24\,528$ signed states, and
\texttt{orthogonal.py} checks \eqref{eq:d4} against all $192$ Weyl
elements for $1\le r\le5$.

\par\medskip
\lead{Use of AI tools}OpenAI Codex assisted with developing and checking
the mathematical arguments, drafting the manuscript, and writing
the verification programs.

\clearpage
\phantomsection
\pdfbookmark[1]{References}{sources}

\begingroup
\begin{thebibliography}{99}
\setlength{\itemsep}{7pt}
\raggedright
\item[]\hspace*{-\leftmargin}{\small\emph{Where an arXiv version is listed, internal numbering and page references follow that version.}}
\bibitem{BB} A.~Bj\"orner and F.~Brenti,
\href{https://doi.org/10.1007/3-540-27596-7}{\emph{Combinatorics of Coxeter Groups}},
Graduate Texts in Mathematics 231, Springer, 2005.
\bibitem{BW} A.~Bj\"orner and M.~Wachs,
\emph{Bruhat order of Coxeter groups and shellability},
\href{https://doi.org/10.1016/0001-8708(82)90029-9}{Adv. Math. \textbf{43} (1982), 87--100}.
\bibitem{Broer} B.~Broer, \emph{Line bundles on the cotangent bundle of the flag variety},
\href{https://doi.org/10.1007/BF01244299}{Invent. Math. \textbf{113}~(1993),~1--20}.
\bibitem{FL} N.~Ford and J.~Levinson,
\emph{Foundations of Boij--S\"oderberg theory for Grassmannians},
\href{https://doi.org/10.1112/S0010437X18007418}{Compos. Math. \textbf{154} (2018), 2205--2238},
\href{https://arxiv.org/pdf/1609.03446v2\#page=21}{arXiv:1609.03446v2}.
\bibitem{Hague} C.~Hague,
\emph{Cohomology of flag varieties and the Brylinski--Kostant filtration},
\href{https://doi.org/10.1016/j.jalgebra.2009.04.001}{J. Algebra \textbf{321} (2009), 3790--3815},
\href{https://arxiv.org/pdf/0803.3424v2\#page=5}{arXiv:0803.3424v2}.
\bibitem{H} J.~E.~Humphreys,
\href{https://doi.org/10.1017/CBO9780511623646}{\emph{Reflection Groups and Coxeter Groups}},
Cambridge Studies in Advanced Mathematics 29, Cambridge University Press, 1990.
\bibitem{Kato} S.~Kato,
\emph{Spherical functions and a $q$-analogue of Kostant's weight multiplicity formula},
\href{https://doi.org/10.1007/BF01389223}{Invent. Math. \textbf{66} (1982), 461--468}.
\bibitem{LQ} A.~Lachowska and Y.~Qi,
\emph{The center of small quantum groups I: the principal block in type A},
\href{https://doi.org/10.1093/imrn/rnx062}{Int. Math. Res. Not. IMRN (2018), no.~20, 6349--6405},
\href{https://arxiv.org/pdf/1604.07380v3\#page=10}{arXiv:1604.07380v3}.
\bibitem{LS} A.~Lascoux and M.-P.~Sch\"utzenberger,
\emph{Sur une conjecture de H.~O.~Foulkes},
C. R. Acad. Sci. Paris S\'er. A--B \textbf{286} (1978), A323--A324.
\bibitem{LLS} C.~Lecouvey, C.~Lenart and A.~Schultze,
\emph{Towards a combinatorial model for $q$-weight multiplicities of simple Lie
algebras} (extended abstract),
\href{https://arxiv.org/abs/2110.15394v2}{arXiv:2110.15394v2} (2022).
\bibitem{L} N.~Libedinsky,
\emph{Polytopal invariance for Lusztig's $q$-weight multiplicities}, preprint,
\href{https://arxiv.org/abs/2610.14275v1}{arXiv:2610.14275v1}~(2026).
\bibitem{Lu} G.~Lusztig,
\emph{Singularities, character formulas, and a $q$-analog of weight multiplicities},
\href{https://www.numdam.org/book-part/AST_1983__101-102__208_0/}{Ast\'erisque \textbf{101--102} (1983), 208--229}.
\bibitem{PT} L.~Patimo and J.~Torres,
\emph{Atoms and charge in type $C_2$},
\href{https://doi.org/10.5802/alco.411}{Algebr. Comb. \textbf{8} (2025), 521--574}.
\bibitem{S} F.~Schremmer,
\emph{Affine Bruhat order and Demazure products},
\href{https://doi.org/10.1017/fms.2024.33}{Forum Math. Sigma \textbf{12}~(2024),~e53}.
\end{thebibliography}
\endgroup
\end{document}